\documentclass[11pt]{article}

\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amsthm,amssymb}
\usepackage[hidelinks]{hyperref}
\hypersetup{
  pdftitle={Sharp stability of lenses among intersections of unit balls},
  pdfauthor={Yiheng Fang}
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\numberwithin{equation}{section}
\newcommand{\R}{\mathbb R}
\newcommand{\HH}{\mathcal H}
\newcommand{\centers}{\mathcal C}
\newcommand{\dH}{d_{\mathrm H}}
\newcommand{\cA}{\mathcal A}
\newcommand{\cV}{\mathcal V}
\newcommand{\conv}{\operatorname{conv}}
\newcommand{\angdist}{\operatorname{dist}_{\mathbb{S}}}

\title{Sharp stability of lenses among\\intersections of unit balls}
\author{Yiheng Fang\thanks{New York University. ORCID: 0009-0002-0607-1355.}}
\date{}

\begin{document}
\maketitle

\begin{abstract}
Among intersections of unit balls of prescribed surface area, a lens
minimizes volume. We prove sharp Hausdorff stability for this reverse
isoperimetric inequality in every dimension \(n\ge 3\). If the two
centers of the comparison lens are at distance \(2a\), with
\(0<\eta\le a\le 1-\eta\), the relative volume excess \(\Delta\) is
comparable to the excess inradius, and the Hausdorff distance to a
congruent lens is at most \(C(n,\eta)\Delta^{2/n}\). The proof gives a
uniform gap between two volume-to-area ratios at fixed inradius and
bounds the surface area lost in a cut through the ridge of a lens.
For each fixed lens, two opposite cuts by unit balls followed by an
area correction give four-ball intersections that attain the exponent
\(2/n\).
\end{abstract}

\section{Introduction}

A lens is the intersection of two balls of the same radius. When the
centers are distinct and the intersection has interior, the boundary
consists of two spherical caps meeting along a sphere of codimension two,
which we call the \emph{ridge}. Among convex bodies that are intersections
of unit balls, the lens of a given surface area minimizes both volume and
inradius. How much can such a body differ from the lens if its volume is
close to the minimum? We show that the answer is determined by the area
lost when a small neighborhood of a ridge point is removed.

Write \(B(x,r)\) for the closed Euclidean ball with center \(x\) and
radius \(r\) in \(\R^n\). A convex body is a compact convex set with
nonempty interior. We denote its volume, surface area and inradius by
\(V(K)\), \(S(K)=\HH^{n-1}(\partial K)\) and \(r(K)\), respectively.
The Hausdorff distance \(\dH(E,F)\) is the least \(\epsilon\ge 0\) for
which each set lies in the closed \(\epsilon\)-neighborhood of the other.
For a unit vector \(e\) and \(0\le a<1\), put
\[
 L_a(e)=B(ae,1)\cap B(-ae,1),\qquad L_a=L_a(e_n),
 \qquad S_a=S(L_a),\quad V_a=V(L_a).
\]
The centered ball of radius \(1-a\) and the width in direction \(e_n\)
give \(r(L_a)=1-a\). When \(S(K)=S_a\), define
\[
 \Delta(K)=\frac{V(K)}{V_a}-1,\qquad
 d(K)=\inf_g \dH(K,gL_a),
\]
where \(g\) ranges over all Euclidean isometries.

\begin{theorem}\label{thm:main}
Let \(n\ge 3\), \(0<\eta<1/2\) and \(\eta\le a\le 1-\eta\).
Suppose that \(K\subset\R^n\) is a convex body given by an arbitrary
intersection of closed unit balls and \(S(K)=S_a\). Then
\begin{align}
 0\le r(K)-(1-a)&\asymp \Delta(K), \label{eq:linear}\\
 d(K)&\le C [r(K)-(1-a)]^{2/n}\le C'\Delta(K)^{2/n}.
 \label{eq:distance}
\end{align}
In particular, either excess vanishes precisely for a congruent copy of
\(L_a\). For each fixed admissible \(a\) and all sufficiently small
\(h>0\), there are intersections \(K_h\) of four unit balls with
\(S(K_h)=S_a\) and
\begin{equation}\label{eq:optimal}
 \Delta(K_h)\asymp h^{n/2},\qquad d(K_h)\asymp h.
\end{equation}
Thus the exponent \(2/n\) in both Hausdorff estimates is optimal even
for a fixed comparison lens.
\end{theorem}

Throughout, \(c,C,C'\) denote positive constants depending only on
\(n,\eta\), whose values may change from line to line. We write
\(X\asymp Y\) if \(cY\le X\le CY\). The restriction on \(a\) keeps the
lens away from both the unit ball and the limit of vanishing inradius.

\paragraph{Background and proof strategy.}
Intersections of unit balls are also called \(1\)-convex bodies.
Drach and Tatarko proved the reverse inradius inequality in arbitrary
dimension \cite[Theorem~B]{DTinradius} and obtained stability estimates
for several reverse isoperimetric inequalities in the plane
\cite{DTplane}. Their solution of the volume minimization problem
\cite{DTvolume} gives the qualitative inequality \(V(K)\ge V_a\)
and its equality case. We give the spherical comparison and the
cutoff argument of \cite[Sections~2--3]{DTvolume} in the form needed
for the quantitative estimates below.

The proof uses two lenses. The parameter \(a\) fixes the area, whereas
\(b=1-r(K)\) fixes the inradius. The spherical comparison gives
\(D=S_b-S(K)\ge 0\) and
\[
  V_b-V(K)\le M_bD,\qquad M_b=\frac{V_b'}{S_b'}.
\]
At first order \(V_b-V_a\) is also \(M_bD\), so subtracting the two
comparisons can lose the entire linear term. The key estimate is
Proposition~\ref{prop:gap}, which improves the coefficient on the right
to \(M_b-c\). The radial comparison has a weight that vanishes at the
ridge. To obtain the uniform improvement we first locate two nearly
antipodal inball contacts and then test every defining ball on a set
of directions bounded away from the ridge. This proves
\eqref{eq:linear} for small \(D\). The cutoff argument gives the
strict comparison needed for the complementary range.

The same contacts determine a direction \(e\) such that a dilation of
\(L_b(e)\) by a factor \(1+O(D)\) contains \(K\).
Each defining ball that fails to contain \(L_b(e)\)
has its largest violation at the ridge. A cut of depth \(h\) there
removes a patch of axial extent of order \(h\) and tangential extent
of order \(\sqrt h\) in each of \(n-2\) directions. Lemma~\ref{lem:ridge}
shows that a fixed fraction of this area is lost even after the cut
face is added. This accounts for the power \(h^{n/2}\).
Two opposite cuts realize the same order, and widths in two directions
detect their depth under every rigid motion.

\section{Comparison at fixed inradius}\label{sec:comparison}

\subsection{Lens formulas and normalization}

Write \(\mathbb{S}^j\) for the unit sphere in \(\R^{j+1}\) and
\(\omega_j=\HH^j(\mathbb{S}^j)\). For \(0\le b<1\), let
\(q_b=\sqrt{1-b^2}\). The lens \(L_b(e)\) is given by
\[
 |x|^2+2b|x\cdot e|\le q_b^2.
\]
On each face the cross section at axial distance \(t\) from the
corresponding ball center has radius \(\sqrt{1-t^2}\), and the meridian
line element is \(dt/\sqrt{1-t^2}\). Hence
\begin{align}
 S_b&=2\omega_{n-2}\int_b^1(1-t^2)^{(n-3)/2}\,dt,\nonumber\\
 V_b&=\frac{2\omega_{n-2}}{n-1}\int_b^1(1-t^2)^{(n-1)/2}\,dt,
 \qquad M_b=\frac{V_b'}{S_b'}=\frac{q_b^2}{n-1}.
 \label{eq:lens}
\end{align}

We use monotonicity of surface area under inclusion of convex bodies.
Indeed, for \(E\subset F\), nearest-point projection onto \(E\) maps
\(\partial F\) onto \(\partial E\). To see surjectivity, follow a
supporting outer normal ray from a point of \(\partial E\) to its last
point in \(F\). For the projections \(p,p'\) of \(x,x'\), the minimizing
property along the segment \([p,p']\) gives
\[
 (x-p)\cdot(p'-p)\le 0,\qquad (x'-p')\cdot(p-p')\le 0.
\]
It follows that \(|p-p'|^2\le (x-x')\cdot(p-p')\), so projection is
\(1\)-Lipschitz and cannot increase Hausdorff measure. If \(E,F\)
both contain \(B(0,s)\), \(s>0\), and \(\dH(E,F)=\epsilon\), then
\[
 E\subset F+B(0,\epsilon)\subset (1+\epsilon/s)F
\]
and the reverse inclusion holds with \(E,F\) interchanged. Monotonicity
and homogeneity therefore give continuity of surface area and volume
under Hausdorff convergence with a common inball.

Center a largest inscribed ball of \(K\) at the origin. Such a ball
exists by maximizing distance to the boundary on \(K\). Write
\begin{align*}
 K&=\bigcap_{\xi\in\centers}B(-\xi,1),\\
 b&=1-r(K)=\min_{y\in\R^n}\max_{\xi\in\centers}|y+\xi|
          =\max_{\xi\in\centers}|\xi|<1 .
\end{align*}
Here we have taken the closure of the bounded family of center vectors,
which leaves \(K\) unchanged. The formula follows by testing inclusion
of a ball centered at \(y\) in every defining ball. By monotonicity,
\[
 \omega_{n-1}(1-b)^{n-1}\le S_a\le S_\eta<\omega_{n-1}.
\]
Thus
\begin{equation}\label{eq:bstar}
 b\ge b_*:=1-\left(\frac{S_\eta}{\omega_{n-1}}\right)^{1/(n-1)}>0.
\end{equation}

There is a finite set \(T\subset\mathbb{S}^{n-1}\) with
\begin{equation}\label{eq:contacts}
 bT\subset\centers,\qquad 0\in\conv T .
\end{equation}
Indeed, the convex hull of the vectors with \(|\xi|=b\) is compact by
Carath\'eodory's theorem. If it missed the origin, strict separation
and compactness would give \(w\) and \(c_0>0\) with
\(w\cdot \xi\ge c_0\) whenever \(|\xi|\) is sufficiently close to \(b\).
For small \(\epsilon>0\), expanding \(|\xi-\epsilon w|^2\) on this set
and using the uniform gap from \(b\) elsewhere would give
\(\max_\xi|\xi-\epsilon w|<b\), a contradiction.

For later use take increasing finite subfamilies containing \(bT\)
with dense union in \(\centers\). For weights \(\lambda_v\ge 0\)
summing to one with \(\sum_{v\in T}\lambda_v v=0\), we have
\[
 \sum_{v\in T}\lambda_v |y+bv|^2=|y|^2+b^2.
\]
Thus each finite intersection has inradius \(1-b\) with center \(0\).
These intersections decrease to \(K\) and converge in Hausdorff
distance, since every limit point of a sequence from the successive
intersections belongs to all of them. Their radial functions decrease
pointwise to that of \(K\).

\subsection{Distribution of radial lengths}

Let \(\rho(u)=\max\{x\ge 0:xu\in K\}\) for \(u\in\mathbb{S}^{n-1}\).
We use the functions
\begin{align*}
 l_b(\theta)&=\sqrt{q_b^2+b^2\cos^2\theta}-b\cos\theta,\\
 \rho_T(u)&=l_b\left(\arccos\max_{v\in T}u\cdot v\right),\\
 \ell_e(u)&=l_b(\arccos |u\cdot e|).
\end{align*}
The parameter \(b\) in \(\ell_e\) will always be clear from the lens
under consideration. The angles lie in \([0,\pi/2]\) by
\eqref{eq:contacts}. Solving the ball inequalities on rays shows that
\(\rho_T\) is the radius of the intersection defined by \(bT\) and
\(\ell_e\) that of \(L_b(e)\). In particular,
\[
 1-b\le \rho\le\rho_T\le q_b,\qquad
 l_b(0)=1-b,\qquad l_b(\pi/2)=q_b.
\]
Differentiating \(l_b^2+2b l_b\cos\theta=q_b^2\) gives
\begin{equation}\label{eq:lprime}
 l_b'(\theta)=\frac{b l_b(\theta)\sin\theta}
                    {l_b(\theta)+b\cos\theta}>0
 \qquad (0<\theta\le \pi/2).
\end{equation}

Use \(du\) for spherical area and \(|U|\) for the area of a spherical
set \(U\). For a function \(f\) on the sphere set
\(F_f(x)=|\{u:f(u)>x\}|\).

\begin{lemma}[Spherical comparison {\cite[Section~2]{DTvolume}}]
\label{lem:spherical}
For each unit vector \(e\) and every \(x\in\R\),
\[
 F_\rho(x)\le F_{\rho_T}(x)\le F_{\ell_e}(x).
\]
\end{lemma}

\begin{proof}
Only the second inequality needs proof. Partition the sphere according
to the maximizing \(v\in T\), ignoring the null set of ties. Along
\(u=v\cos\theta+w\sin\theta\), for a unit vector \(w\perp v\), the cell
of \(v\) occupies an initial interval of \([0,\pi/2]\). In fact each
competitor \(v'\) imposes
\[
 (1-v\cdot v')\cos\theta\ge (w\cdot v')\sin\theta .
\]
With respect to the weight \(\sin^{n-2}\theta\), the fraction of this
interval on which \(l_b(\theta)>x\) can only increase upon extending
the interval to \([0,\pi/2]\), by \eqref{eq:lprime}. On the full
interval this fraction is \(F_{\ell_e}(x)/\omega_{n-1}\), as seen by
splitting the sphere into hemispheres about \(e\) and \(-e\).
Multiplying by the mass of each original interval, integrating in \(w\)
and summing over \(v\) proves the assertion.
\end{proof}

\subsection{Two terms in the area difference}

For \(1-b\le x\le q_b\) and \(\xi\in\centers\), put
\[
 P(x)=\frac{x^n}{n},\qquad A_b(x)=\frac{2x^n}{x^2+q_b^2},
 \qquad \sigma(\xi)=b^2-|\xi|^2 .
\]
Polar integration gives \(V(K)=\int P(\rho)\,du\), with integrals in
\(u\) taken over \(\mathbb{S}^{n-1}\) unless otherwise specified. To compare
areas, first suppose that \(\centers\) is finite. Almost every ray has
a unique active \(\xi=\xi(u)\), meaning that \(|\rho u+\xi|=1\).
Indeed, distinct unit spheres meet in dimension at most \(n-2\), and
radial projection is Lipschitz on the boundary, which stays away from
the origin. The outer unit normal \(N=\rho u+\xi\) satisfies
\[
 2\rho\,u\cdot N=\rho^2+q_b^2+\sigma(\xi).
\]
Where the active ball is unique, its positive radial root is smooth
locally. The differential of \(u\mapsto\rho(u)u\) in direction \(\zeta\)
is \(\rho\zeta+(\partial_\zeta\rho)u\). Projection onto \(u^\perp\)
therefore gives \(\rho I\) on tangent vectors and multiplies surface
area by \(u\cdot N\). The area density of the radial graph is
\[
 \frac{\rho^{n-1}}{u\cdot N}
   =\frac{2\rho^n}{\rho^2+q_b^2+\sigma(\xi)} .
\]
The seams have zero surface area. Consequently
\begin{equation}\label{eq:error}
 E:=\int A_b(\rho)\,du-S(K)
   =\int\frac{A_b(\rho)\sigma(\xi(u))}
               {\rho^2+q_b^2+\sigma(\xi(u))}\,du\ge 0 .
\end{equation}
For a lens, \(E=0\). For arbitrary families we use the first expression
to define \(E\). The inequality \(E\ge 0\) passes to the limit by the
finite approximation above, bounded convergence and area continuity.

On the radial interval \(A_b'>0\), and
\begin{equation}\label{eq:ratio}
 R_b(x):=\frac{P'(x)}{A_b'(x)}
  =\frac{(x^2+q_b^2)^2}{2((n-2)x^2+nq_b^2)},\qquad
 R_b(q_b)=M_b.
\end{equation}
The derivative with respect to \(x^2\) has the sign of
\((n-2)x^2+(n+2)q_b^2\), so \(R_b\) is strictly increasing.
Put \(W_b=(M_b-R_b)A_b'\). Integrating derivatives from \(1-b\)
to each radial length and applying Fubini's theorem gives
\begin{align}
 D&:=S_b-S(K)
   = E+\int_{1-b}^{q_b} A_b'(x)(F_{\ell_e}-F_\rho)(x)\,dx,
 \label{eq:D}\\
 G&:=M_bD-(V_b-V(K))\nonumber\\
  &=M_bE+\int_{1-b}^{q_b} W_b(x)(F_{\ell_e}-F_\rho)(x)\,dx .
 \label{eq:G}
\end{align}
By Lemma~\ref{lem:spherical}, \(D\ge 0\), \(V(K)\le V_b\) and
\(0\le G\le M_bD\). In particular \(S(K)=S_a\) implies \(b\le a\)
by \eqref{eq:lens}. Henceforth we work on
\[
 I=[b_*,1-\eta].
\]
For \(b\in I\) and \(1-b\le x\le q_b\), compactness gives
\(A_b'(x)\asymp 1\) and \(M_b\asymp 1\). Given \(\epsilon>0\), we
also have \(W_b(x)\ge c_\epsilon>0\) for \(x\le q_b-\epsilon\),
where the lower bound may depend on \(\epsilon\).

\section{A uniform gap in the volume-to-area ratio}\label{sec:gap}

The difficulty in comparing \eqref{eq:D} and \eqref{eq:G} is that
\(W_b(q_b)=0\). We first use the part of the integral where \(W_b\)
is bounded below to determine an axis. The term \(E\) then controls
the average radial loss that the weight might miss.

\begin{proposition}\label{prop:gap}
Suppose that \(K\) is normalized as in Section~\ref{sec:comparison},
\(b\in I\), and \(T\) satisfies \eqref{eq:contacts}. There exists
\(e\in T\) such that
\begin{equation}\label{eq:gap}
 \|\rho_T-\ell_e\|_\infty\le CG,\qquad D\le CG .
\end{equation}
In particular, \(V_b-V(K)\le (M_b-c)D\).
\end{proposition}

\begin{proof}
We first take a finite defining family. Splitting the difference of
distribution functions at \(F_{\rho_T}\) in \eqref{eq:G} gives
\begin{equation}\label{eq:split}
 \begin{aligned}
 G={}&M_bE+\int_{1-b}^{q_b} W_b(x)(F_{\ell_e}-F_{\rho_T})(x)\,dx\\
     &+\int_{\mathbb{S}^{n-1}}\int_{\rho(u)}^{\rho_T(u)} W_b(x)\,dx\,du .
 \end{aligned}
\end{equation}
All three terms are nonnegative by Lemma~\ref{lem:spherical} and
\(\rho\le\rho_T\). The distribution of \(\ell_e\) is independent
of \(e\).

\smallskip
\noindent\emph{Locating the axis.}
Choose \(e,f\in T\) with \(e\cdot f\le 0\), possible by
\eqref{eq:contacts}. Fix \(\alpha=\pi/32\) and for
\(\alpha\le s\le 2\alpha\) set
\(C_s(v)=\{u:u\cdot v\ge\cos s\}\).
The sublevel sets of \(\rho_T\) and \(\ell_e\) at \(l_b(s)\) are
\(\bigcup_{v\in T}C_s(v)\) and \(C_s(e)\cup C_s(-e)\), respectively.
The latter has the same area as \(C_s(e)\cup C_s(f)\), since both
pairs of caps are disjoint. Thus
\begin{equation}\label{eq:caps}
 (F_{\ell_e}-F_{\rho_T})(l_b(s))=
 \left|\left(\bigcup_{v\in T} C_s(v)\right)
       \setminus\bigl(C_s(e)\cup C_s(f)\bigr)\right|.
\end{equation}

Fix \(v\in T\) and let \(d=\min\{\angdist(v,e),\angdist(v,f)\}\),
where \(\angdist\) is angular distance. We claim that the right side
of \eqref{eq:caps} is at least \(cd\). This is immediate if \(d=0\).
If \(d\ge 4\alpha\), the entire cap \(C_s(v)\) contributes up to a
null set, and \(d\le\pi\). For \(0<d<4\alpha\), the farther of the
two centers is at distance at least \(\pi/2-d>2s\) from \(v\).
Write the nearer one as \(p=v\cos d+w_0\sin d\) for a unit vector
\(w_0\perp v\). Choose \(0<\kappa<\min\{1/8,\sin(\alpha/2)/\pi\}\).
Consider
\[
 u=v\cos t+w\sin t,\qquad
 s-\kappa d<t<s,\quad w\perp v,\quad |w|=1,\quad w\cdot w_0\le-1/2 .
\]
Then \(t\ge\alpha/2\), and \(\sin d\ge 2d/\pi\) gives
\[
 u\cdot p\le\cos t-\tfrac12\sin t\sin d
 \le\cos s+\kappa d-\frac{\sin(\alpha/2)}{\pi}d<\cos s .
\]
These points contribute to \eqref{eq:caps} and have area at least
\(cd\) by spherical polar integration, proving the claim.

On \([\alpha,2\alpha]\), \(W_b(l_b(s))l_b'(s)\) is bounded below
by a positive constant, uniformly in \(b\in I\). Changing variables
\(x=l_b(s)\) in the first integral of \eqref{eq:split} now gives
\(d\le CG\) for every \(v\in T\). In a convex combination representing
\(0\), replace each \(v\) by its nearer center. For some
\(\lambda\in[0,1]\) this gives
\[
 \tfrac12|e+f|\le |\lambda e+(1-\lambda)f|\le CG ,
\]
where the first inequality follows from \((e+f)\perp(e-f)\).
Every \(v\) is therefore within \(CG\) of \(e\) or \(-e\), and
\(e,f\in T\) supply representatives near both. It follows that
\[
 \left|\max_{v\in T} u\cdot v-|u\cdot e|\right|\le CG .
\]
Since \(l_b(\arccos t)\) is uniformly Lipschitz in \(t\in[0,1]\),
this proves the first inequality of \eqref{eq:gap}.

\smallskip
\noindent\emph{Controlling the transverse displacement of a center.}
Write any defining vector as \(\xi=ze+tw\), where \(t\ge 0\) and
\(w\perp e\) is a unit vector. We show that
\begin{equation}\label{eq:transverse}
 t\le C\bigl(\sigma(\xi)+G\bigr).
\end{equation}
It suffices to treat \(t>0\) and \(\sigma(\xi)\le\eta t/4\). Then
\[
 b-|z|=\frac{\sigma(\xi)+t^2}{b+|z|}\le \frac{2t}{b_*}.
\]
Take the set \(U\) of directions satisfying
\[
 b_*/32\le |u\cdot e|\le b_*/16,\qquad
 z(u\cdot e)\ge 0,\qquad u\cdot w\ge 1/2 .
\]
Its area is bounded below uniformly by rotational invariance and
reflection. On \(U\) we have
\(u\cdot \xi-b|u\cdot e|\ge t/2-(b-|z|)|u\cdot e|\ge t/4\).
For \(x=\ell_e(u)\) the lens equation gives
\begin{equation}\label{eq:violation}
 |xu+\xi|^2-1=2x(u\cdot \xi-b|u\cdot e|)-\sigma(\xi).
\end{equation}
Since \(x\ge\eta\), this is at least \(\eta t/4\) on \(U\).
Thus \(\rho(u)<x\), and \(x-\rho(u)\ge\eta t/16\) since the radial
derivative of the squared norm is bounded in absolute value by \(4\)
on \([0,1]\).

On this same patch \(x\le q_b-\epsilon\) for a uniform \(\epsilon>0\),
by \(b\ge b_*\) and \(|u\cdot e|\ge b_*/32\). Restricting the last
integral of \eqref{eq:split} to \(U\) and stopping at
\(\min\{\ell_e,\rho_T\}\) gives
\begin{align*}
 G&\ge c_\epsilon\int_U\bigl(\min\{\ell_e,\rho_T\}-\rho\bigr)\,du\\
  &\ge c_\epsilon |U|
    \left(\eta t/16-\|\rho_T-\ell_e\|_\infty\right)
   \ge c_1t-CG .
\end{align*}
This proves \eqref{eq:transverse}.

\smallskip
\noindent\emph{Integrating over active balls.}
At almost every \(u\) choose the active \(\xi=\xi(u)\).
The right side of \eqref{eq:violation} is at most \(2t\), since
\(|z|\le b\). Replacing \(\ell_e(u)\) by \(\rho_T(u)\) in the squared
norm increases it by at most \(CG\). At \(\rho(u)\) the radial
derivative is \(2u\cdot N\ge q_b^2\), and it increases thereafter.
Hence
\[
 0\le \rho_T(u)-\rho(u)\le C(t+G)\le C(\sigma(\xi(u))+G).
\]
In \eqref{eq:error} we have \(A_b(\rho)\ge\eta^n\) and
\(\rho^2+q_b^2+\sigma(\xi)\le 2\). Thus
\(\int\sigma(\xi(u))\,du\le CE\le CG\). Using the uniform bound on
\(A_b'\) gives
\begin{align*}
 D&=E+\int\bigl(A_b(\ell_e)-A_b(\rho)\bigr)\,du\\
  &\le E+C\|\ell_e-\rho_T\|_\infty+C\int(\rho_T-\rho)\,du
   \le CG .
\end{align*}
For an infinite family, take the finite approximations of
Section~\ref{sec:comparison} with \(b,T,e,f\) fixed. Both \(D\) and
\(G\) converge by continuity of area and volume. The estimates used
only \(b\in I\) and \eqref{eq:contacts}, so they apply throughout
this approximation. The final assertion follows from the definition
of \(G\).
\end{proof}

\section{Volume excess at prescribed surface area}\label{sec:volume}

Return to \(S(K)=S_a\). Since \(-S_t'\asymp 1\) on \(I\),
\begin{equation}\label{eq:Dlinear}
 D=S_b-S_a\asymp a-b=r(K)-(1-a).
\end{equation}
By \eqref{eq:lens}, \(V_b-V_a=\int_b^a M_t(-S_t')\,dt\).
Subtracting \(V_b-V(K)=M_bD-G\) and using Proposition~\ref{prop:gap}
gives
\begin{equation}\label{eq:local}
 V(K)-V_a=G-\int_b^a(M_b-M_t)(-S_t')\,dt\ge cD-CD^2 .
\end{equation}
Indeed, \(0\le M_b-M_t\le C(a-b)\) on the integration interval.
This proves the required lower bound when \(a-b\) is small. We next
give a strict lower bound depending continuously on \(a,b\) when
\(a>b\), using the cutoff comparison of
\cite[Section~3]{DTvolume}.

\subsection{Truncating the radial function}

For \(1-a\le s\le 1-b\) put \(\beta=1-s\) and
\(l(u)=l_\beta(\arccos |u\cdot e|)\). With \(s\le y\le q_\beta\)
define the integrals
\[
 \cA(s,y)=\int A_\beta(\min\{l,y\})\,du,\qquad
 \cV(s,y)=\int P(\min\{l,y\})\,du .
\]
Here \(\cA\) uses the density \(A_\beta\) also on the truncated part.
For fixed \(s\) it increases continuously and strictly with \(y\),
since \(\{l>y\}\) has positive area below \(q_\beta\). Its endpoint
values satisfy
\[
 \cA(s,s)=\omega_{n-1}s^{n-1}\le S_a\le S_\beta=\cA(s,q_\beta)
\]
by the inball bound at \(1-b\) and \eqref{eq:lens}. Both inequalities
are strict for interior \(s\). There is therefore a unique
\(y=y_a(s)\) with \(\cA(s,y)=S_a\). The solution is continuous jointly
in \(a,s\) on the feasible set, since any subsequential limit of
solutions must solve the limiting equation.

At \(s=1-b\), set \(y=y_a(s)\) and \(m=\min\{\ell_e,y\}\).
By definition, \(\int(A_b(\rho)-A_b(m))\,du=E\).
Using \eqref{eq:ratio} and integrating the derivatives in the radial
variable gives
\begin{equation}\label{eq:truncate}
 \begin{aligned}
 V(K)-\cV(s,y)
   &= R_b(y)E\\
   &\quad+\int_{1-b}^{q_b} A_b'(x)\bigl(R_b(x)-R_b(y)\bigr)
                           (F_\rho-F_m)(x)\,dx
   \ge 0 .
 \end{aligned}
\end{equation}
Indeed, below \(y\) we have \(F_m=F_{\ell_e}\ge F_\rho\) by
Lemma~\ref{lem:spherical}, and above \(y\) we have \(F_m=0\).
The sign of \(R_b(x)-R_b(y)\) changes at the same point.

\begin{lemma}\label{lem:cutoff}
If \(a>b\), then \(s\mapsto\cV(s,y_a(s))\) is strictly increasing on
\([1-a,1-b]\).
\end{lemma}

\begin{proof}
Fix an interior \(s\) and write \(y=y_a(s)\). There is a unique
\(\tau\in(0,\pi/2)\) with \(l_\beta(\tau)=y\). By \eqref{eq:lprime},
\(\tau\) is locally smooth in the independent variables \(s,y\).
In spherical polar coordinates we have
\[
 \frac{\cA(s,y)}{2\omega_{n-2}}
 =\int_0^\tau A_\beta(l_\beta(\theta))\sin^{n-2}\theta\,d\theta
   +A_\beta(y)\int_\tau^{\pi/2}\sin^{n-2}\theta\,d\theta .
\]
Replacing \(A_\beta\) by \(P\) gives the formula for \(\cV\).
In each partial derivative the boundary terms from the moving
\(\tau\) cancel, since the two densities coincide there. Thus
\(\cA_y=A_\beta'(y)|\{l>y\}|>0\) and
\(\cV_y/\cA_y=R_\beta(y)\). Implicit differentiation yields
\begin{equation}\label{eq:path}
 \frac{d}{ds}\cV(s,y_a(s))=\cV_s-R_\beta(y)\cA_s .
\end{equation}
On the part \(l>y\), keeping \(y\) fixed gives
\[
 \partial_s P(y)=0,\qquad
 \partial_s A_\beta(y)=-\frac{4\beta y^n}{(y^2+q_\beta^2)^2}<0 .
\]
This part contributes strictly positively to \eqref{eq:path}.

For \(0\le\theta\le\tau\), write \(x=l_\beta(\theta)\) and set
\[
 m_\theta=x+\beta\cos\theta,\qquad
 X=x\sin\theta=\sin\phi,\qquad Z=\beta+x\cos\theta=\cos\phi .
\]
These coordinates satisfy \(X^2+Z^2=1\) and \(Z>0\). Differentiating
\(x^2+2\beta x\cos\theta=q_\beta^2\) and then \(X=\sin\phi\) gives
\[
 x_s=\frac{Z}{m_\theta},\qquad x_\theta=\frac{\beta X}{m_\theta},
 \qquad \phi_s=\frac{\sin\theta}{m_\theta},\qquad
 \phi_\theta=\frac{x}{m_\theta}.
\]
In particular, \(x^2+q_\beta^2=2xm_\theta\) and
\(X_\theta=Zx/m_\theta\), so
\begin{align*}
 A_\beta(x)\sin^{n-2}\theta&=X^{n-2}\phi_\theta,\\
 \partial_s P(x)\sin^{n-2}\theta&=X^{n-2}X_\theta .
\end{align*}
In the first identity integrate in \(\phi\) before differentiating in
\(s\) with \(\tau\) fixed. In the second, integrate directly in \(X\).
The resulting contributions to \(\cA_s\) and \(\cV_s\), divided by
\(2\omega_{n-2}\), are respectively
\[
 (y\sin\tau)^{n-2}\frac{\sin\tau}{m_\tau},
 \qquad \frac{(y\sin\tau)^{n-1}}{n-1}.
\]
The ratio of the second to the first is
\[
 \frac{ym_\tau}{n-1}\ge
 \frac{ym_\tau^2}{nm_\tau-y}=R_\beta(y),
\]
where the inequality follows from \(m_\tau\ge y\) and the equality
from \eqref{eq:ratio}. This proves nonnegativity of the remaining
contribution to \eqref{eq:path}. The derivative is consequently
positive throughout the open interval. Continuity at the endpoints
gives strict increase on the closed interval, including the case
\(y_a(1-b)=1-b\).
\end{proof}

\subsection{Comparison of the two excesses}

At \(s=1-a\) we have \(y_a(1-a)=q_a\). By Lemma~\ref{lem:cutoff},
\[
 \cV(1-b,y_a(1-b))-\cV(1-a,q_a)
   =\cV(1-b,y_a(1-b))-V_a>0
\]
whenever \(a>b\). For any fixed \(\delta>0\), this continuous
difference has a positive minimum on the compact set defined by
\[
 b\in I,\qquad \eta\le a\le 1-\eta,\qquad
 a-b\ge\delta,\qquad \omega_{n-1}(1-b)^{n-1}\le S_a ,
\]
provided this set is nonempty.
Choose \(\delta\) so that \eqref{eq:local} gives a positive multiple
of \(D\) for \(a-b\le\delta\). On the complementary range use
\eqref{eq:truncate}, the positive minimum above and boundedness of
\(D\). Together with \(V(K)\le V_b\) this gives
\begin{equation}\label{eq:volume}
 cD\le V(K)-V_a\le V_b-V_a\le CD .
\end{equation}
Since \(V_a\asymp 1\), equations \eqref{eq:Dlinear} and
\eqref{eq:volume} prove \eqref{eq:linear}.

\section{Ridge cuts and Hausdorff distance}\label{sec:ridge}

We now convert the area difference \(D\) into a bound for the depth of
each cut. The estimate allows a small dilation of the comparison lens,
since the two contact directions found in Proposition~\ref{prop:gap}
need only be approximately antipodal.

\begin{lemma}\label{lem:ridge}
Let \(F=kL_b(e)\), where \(b\in I\) and \(1\le k\le 2\).
For a unit vector \(w\perp e\) set \(p=q_b w\).
Suppose a convex body \(J\subset F\) lies in the halfspace
\(\nu\cdot x\le m\), where \(\nu=\mu w+\gamma e\) is a unit vector
with \(\mu\ge 0\). If \(H=\nu\cdot p-m>0\), then
\begin{equation}\label{eq:ridge}
 S(F)-S(J)\ge c\min\{H,1\}^{n/2}.
\end{equation}
\end{lemma}

\begin{proof}
By monotonicity it suffices to replace \(J\) by
\(F\cap\{\nu\cdot x\le m\}\). The cutting plane crosses the interior
of \(F\), since \(J\) has interior and
\(\nu\cdot(kp)-m=H+(k-1)\mu q_b\ge H\).
Let \(U=\partial F\cap\{\nu\cdot x>m\}\), and denote the outer unit
normal of \(F\) by \(N\) where it exists. Applying the divergence
theorem to the constant field \(\nu\) on the removed part gives
the new planar area as \(\int_U\nu\cdot N\,d\HH^{n-1}\), since
the planar outer normal of that part is \(-\nu\).
Thus the loss of area is exactly
\begin{equation}\label{eq:flux}
 \int_U(1-\nu\cdot N)\,d\HH^{n-1}.
\end{equation}

Choose \(\varepsilon\in\{-1,1\}\) so that \(\varepsilon\gamma\le 0\).
On the corresponding face use coordinates
\[
 x=k(R(z)v+\varepsilon ze),\qquad R(z)=\sqrt{1-(b+z)^2},
\]
where \(v\) is a unit vector in \(e^\perp\) and \(0<z<\eta/2\).
Then \(N=R(z)v+\varepsilon(b+z)e\), whence
\(\nu\cdot N\le q_b\le q_{b_*}<1\). On this interval \(R(0)=q_b\),
\(R(z)\ge c\) and \(|R'(z)|\le C\). Consequently
\begin{align*}
 \nu\cdot(kp-x)
 &=k\bigl(\mu(q_b-R(z)v\cdot w)-\varepsilon\gamma z\bigr)\\
 &\le C(z+|v-w|^2),
\end{align*}
using \(1-v\cdot w=|v-w|^2/2\). Put \(h=\min\{H,1\}\).
For a sufficiently small fixed \(c_0>0\), the patch
\[
 0<z<c_0 h,\qquad |v-w|<c_0\sqrt h
\]
lies in \(U\). Its area element is \(k^{n-1}R(z)^{n-3}\,dz\,dv\),
where \(dv\) is spherical area in \(e^\perp\). A chordal cap of
radius \(d\le 1\) on \(\mathbb{S}^{n-2}\) has area comparable to \(d^{n-2}\),
as follows by integrating \(\sin^{n-3}t\) up to \(2\arcsin(d/2)\).
The patch therefore contributes at least
\(ch^{1+(n-2)/2}\) to \eqref{eq:flux}.
\end{proof}

\subsection{Comparison with one oriented lens}

Choose \(e\) from Proposition~\ref{prop:gap} and write \(L=L_b(e)\).
Since \(\rho\le\rho_T\), \(G\le M_bD\) and \(\ell_e\ge\eta\), we have
\[
 K\subset kL,\qquad k=1+CD .
\]
It suffices to consider \(D\) below a fixed positive threshold, since
\(K\) and \(L_a(e)\) contain the origin and lie in the unit ball.
We may therefore assume \(D\le 1\) and \(k\le 2\), so that
\begin{equation}\label{eq:dilation}
 S(kL)-S(K)=(k^{n-1}-1)S_b+D\le CD .
\end{equation}

For each \(\xi\in\centers\), write \(\xi=ze+tw\) as in
\eqref{eq:transverse} and put \(p=q_b w\). If \(t=0\), any unit
\(w\perp e\) will do. For \(x\in L\), the lens inequality gives
\begin{align*}
 |x+\xi|^2
 &\le q_b^2+2(|z|-b)|x\cdot e|+|\xi|^2+2q_b t\\
 &\le q_b^2+|\xi|^2+2q_b t=|p+\xi|^2 .
\end{align*}
Thus the largest distance from \(-\xi\) to \(L\) occurs at the ridge
point \(p\). If \(H=|p+\xi|-1>0\), take
\[
 \nu=\frac{p+\xi}{|p+\xi|},\qquad m=1-\nu\cdot \xi .
\]
The ball \(B(-\xi,1)\) lies in the halfspace \(\nu\cdot x\le m\).
Here \(\nu\in\operatorname{span}\{w,e\}\), \(\nu\cdot w>0\) and
\(\nu\cdot p-m=H\le 1\). Applying Lemma~\ref{lem:ridge} with \(J=K\)
and using \eqref{eq:dilation} yields \(H\le CD^{2/n}\).

Let \(H_*\) be the supremum of the positive violations \(H\), with
\(H_*=0\) if there are none. For
\(\lambda=H_* /(1+H_*-b)\) we have \(0\le\lambda\le H_*/\eta\),
and for every \(x\in L\) and \(\xi\in\centers\),
\[
 |(1-\lambda)x+\xi|
 \le(1-\lambda)|x+\xi|+\lambda |\xi|
 \le(1-\lambda)(1+H_*)+\lambda b=1 .
\]
It follows that \((1-\lambda)L\subset K\subset kL\).
Since \(L\subset B(0,1)\), comparison on rays gives
\[
 \dH(K,L)\le\max\{\lambda,k-1\}\le CD^{2/n}.
\]
The derivative of \(l_b(\theta)\) with respect to \(b\) is bounded
on \(I\times[0,\pi/2]\), so
\(\dH(L,L_a(e))\le C(a-b)\). The triangle inequality,
\eqref{eq:Dlinear} and \eqref{eq:volume} now prove \eqref{eq:distance}.
If \(\Delta(K)=0\), then \(D=0\), \(b=a\), and the inclusions above
give \(K=L_a(e)\) in the chosen coordinates. The converse follows by
invariance under isometries.

\section{Sharpness for each fixed lens}\label{sec:sharp}

Fix \(a\in[\eta,1-\eta]\) and take \(e=e_n\), \(w=e_1\).
First observe that \(b_*<\eta\). Indeed, for the lens with parameter
\(\eta\), the radial function exceeds \(1-\eta\) except at the poles.
Strict increase of \(A_\eta\) and \eqref{eq:error} with \(E=0\) give
\(S_\eta>\omega_{n-1}(1-\eta)^{n-1}\), proving the claim by
\eqref{eq:bstar}. We may therefore vary \(b\) in
\([a-\epsilon,a]\subset I\) with \(\epsilon=(\eta-b_*)/2\).

\subsection{Two opposite cuts}

For small \(h>0\), put
\[
 d_b=1-q_b+h,\qquad
 J(b,h)=L_b(e)\cap B(d_b w,1)\cap B(-d_b w,1).
\]
Since \(q_b>1-b\) on \(I\), compactness gives \(0<c\le d_b<b\)
for sufficiently small \(h\), uniformly in \(b\). Thus the centered
inball persists. Both the half-width in direction \(e\) and the
inradius are \(1-b\).

We claim that
\begin{equation}\label{eq:cuts}
 ch^{n/2}\le S_b-S(J(b,h))\le Ch^{n/2}.
\end{equation}
The lower bound follows from Lemma~\ref{lem:ridge} with \(k=1\),
\(\nu=w\) and \(m=1-d_b=q_b-h\). For the upper bound it suffices to
count the area removed from \(\partial L_b(e)\), since every retained
point of this boundary belongs to \(\partial J(b,h)\).
Write \(x=R(z)v\pm ze\) on either face, with \(R(z)=\sqrt{1-(b+z)^2}\),
\(0\le z\le 1-b\) and \(v\) a unit vector in \(e^\perp\). If
\(|x+s d_b w|>1\) for \(s\in\{-1,1\}\), then \(|x|^2=q_b^2-2bz\)
gives
\[
 2bz+2d_b\bigl(q_b-R(z)v\cdot(sw)\bigr)
   <(q_b+d_b)^2-1=2h+h^2 .
\]
Both terms on the left are nonnegative. It follows that \(z\le Ch\),
so \(R(z)\ge c\) for small \(h\), and
\[
 R(z)|v-sw|^2=2R(z)(1-v\cdot(sw))\le Ch .
\]
Integrating the area element \(R(z)^{n-3}\,dz\,dv\) over these
patches on both faces for the two choices of sign gives the upper
bound in \eqref{eq:cuts} by the cap estimate in Lemma~\ref{lem:ridge}.

\subsection{Exact area correction}

For fixed \(h\), the radial function of \(J(b,h)\) is the minimum
of the four roots
\[
 -u\cdot \xi+\sqrt{(u\cdot \xi)^2+1-|\xi|^2},
 \qquad \xi\in\{be,-be,d_b w,-d_b w\}.
\]
It varies continuously in \(b\), uniformly in \(u\) by compactness.
Thus \(J(b,h)\) is Hausdorff continuous in \(b\), and its surface
area is continuous by the common inball bound. At \(b=a\) the area
is strictly below \(S_a\). At \(b=a-Mh^{n/2}\), equations
\eqref{eq:lens} and \eqref{eq:cuts} give
\[
 S(J(b,h))-S_a\ge
 \left(M\min_{t\in I}(-S_t')-C\right)h^{n/2}>0
\]
for a fixed sufficiently large \(M\) and all small \(h\). Take
\(b_h\) to be the largest solution of \(S(J(b_h,h))=S_a\) in
\([a-Mh^{n/2},a]\), which exists by continuity. Set \(K_h=J(b_h,h)\).
By \eqref{eq:Dlinear}, \eqref{eq:volume}, \eqref{eq:cuts} and the
Hausdorff bound already proved,
\begin{equation}\label{eq:restored}
 \Delta(K_h)\asymp S_{b_h}-S_a\asymp a-b_h\asymp h^{n/2},
 \qquad d(K_h)\le Ch.
\end{equation}

\subsection{A lower bound uniform over isometries}

For a unit direction \(u\), the half-width of a convex body \(E\) is
\[
 \frac12\left(\max_{x\in E}u\cdot x-\min_{x\in E}u\cdot x\right).
\]
It is translation invariant and changes by at most the Hausdorff
distance, since each extremum does. Fix an isometry \(g\), put
\(\delta=\dH(K_h,gL_a)\), and let \(v\) be a unit vector along the
axis of \(gL_a\). Set \(t=|e\cdot v|\).
In direction \(e\) the half-width of the moved lens is at least its
radial length measured from its center, by central symmetry. Hence
\begin{equation}\label{eq:tilt}
 1-b_h+\delta\ge \sqrt{q_a^2+a^2t^2}-at
                    \ge 1-a+a(1-a)(1-t).
\end{equation}
The second inequality is the tangent bound at \(1\) for
\(f(t)=\sqrt{q_a^2+a^2t^2}-at\), since \(f'(1)=-a(1-a)\) and
\[
 f''(t)=\frac{a^2q_a^2}{(q_a^2+a^2t^2)^{3/2}}>0 .
\]
In particular, \(1-t\le(\delta+a-b_h)/(a(1-a))\).

In direction \(w\) the two cuts bound the half-width of \(K_h\) by
\(q_{b_h}-h\). The moved lens contains a translate of the disk of
radius \(q_a\) in \(v^\perp\), the convex hull of its ridge.
Its half-width in direction \(w\) is therefore at least
\(q_a\sqrt{1-(w\cdot v)^2}\ge q_a t\), since \(w\perp e\).
Combining this with \eqref{eq:tilt}, boundedness of \(q_b'\) on
\(I\) and \eqref{eq:restored}, we obtain
\[
 h\le\delta+q_{b_h}-q_a+q_a(1-t)
   \le C\bigl(\delta+h^{n/2}\bigr).
\]
Here \(n\ge 3\) ensures \(h^{n/2}=o(h)\). Absorbing this term gives
\(\delta\ge ch\) uniformly in \(g\) for all sufficiently small \(h\).
Taking the infimum proves \eqref{eq:optimal}.

In particular, along \(h_j=2^{-j}\) for all sufficiently large \(j\),
the positive excesses \(\Delta(K_{h_j})\) tend to zero. For every
\(\alpha>2/n\),
\[
 \frac{d(K_{h_j})}{\Delta(K_{h_j})^\alpha}
 \ge c\,\Delta(K_{h_j})^{2/n-\alpha}\longrightarrow\infty .
\]
By \eqref{eq:linear} the same conclusion holds with the excess
inradius in the denominator. This completes the proof of
Theorem~\ref{thm:main}.

\bibliographystyle{plain}
\bibliography{refs}

\end{document}